\documentclass[a4paper,10pt]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{155664}
\definecolor{lightink}{HTML}{56717B}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A finite-population correction for sampling without replacement},pdfauthor={Wentao Meng (contributor)}}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{1.5ex plus 0.4ex}{.8ex}
\titlespacing*{\subsection}{0pt}{1.3ex plus 0.4ex}{.6ex}
\setlist{itemsep=0pt,topsep=.3em,leftmargin=1.6em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ee}{\mathrm e}

\newcommand{\ind}{\mathbf 1}
\newcommand{\atanh}{\operatorname{atanh}}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\begin{document}
\noindent{\small\color{lightink} PROBABILITY \quad / \quad PREPRINT \hfill 15 December 2026}\par
\vspace{.55em}
{\noindent\LARGE\bfseries A finite-population correction for sampling\\[.11em]without replacement\par}
\smallskip
\noindent{\color{ink}A variance bound under product weights and a short proof by exponential tilting}\par
\noindent{\large Wentao Meng}\quad{\small Contributor \quad\href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}\par
\noindent{\color{ink}\rule{\linewidth}{.65pt}}\par
\noindent\textbf{Abstract.}
For a sample of size $n$ from $N$ numbers in $[0,1]$, assign each subset probability proportional to a product of arbitrary positive weights. We bound the variance of the sample sum by $n(N-n)/(4(N-1))$. The bound holds throughout the exponential family generated by the sum. It therefore gives a moment generating function bound and, in the uniform case, the improvement of Serfling's inequality asked for by Greene and Wellner in equation (1.4) of \cite{hyp}. For even $N$ both the variance constant and the quadratic coefficient are optimal for every $n$. For odd populations we determine the optimal ratio of the two weights and the size of the improvement over equal weights. An application of the Lee--Kim reduction gives the sharp even-size constant for weighted sums of bounded exchangeable variables.

\smallskip
\noindent{\small\color{lightink}\textbf{Provenance.} This contribution was produced primarily with OpenAI Codex, which developed the argument, performed computational checks and drafted the text. The contributor directed the work and has checked and understood parts of it. The proofs have not been externally refereed or formally verified.}\par

\section{A question about the sample mean}
Fix $N\ge2$ numbers $x_i\in[A,B]$, where $A<B$. Choose a subset $S$ of size $1\le n<N$ with
\begin{equation}\label{law}
 \Pp_w(S)=\frac{\prod_{i\in S}w_i}{\sum_{|T|=n}\prod_{j\in T}w_j},\qquad w_i>0.
\end{equation}
Equivalently, take independent inclusion indicators with odds $w_i$ and condition on their sum being $n$. This is rejective sampling \cite{bc}. Drawing successive items with probabilities proportional to their remaining weights generally gives a different law. Write $m=N-n$, $Z=\sum_{i\in S}x_i$, $\overline X=Z/n$.
\begin{theorem}\label{main}
For every such population and all $t\in\mathbb R$,
\begin{align}
 \Var_w Z&\le\frac{nm}{4(N-1)}(B-A)^2,\label{var}\\
 \log\E_w\exp\{t(Z-\E_w Z)\}&\le\frac{nm}{8(N-1)}(B-A)^2t^2.\label{mgf}
\end{align}
If $n,m\ge2$, equality in \eqref{var} holds precisely when $N$ is even, each endpoint occurs $N/2$ times and the weights are all equal. For $n=1$ or $m=1$, the selected or omitted value, respectively, must take the two endpoints with equal probabilities.
\end{theorem}
For equal weights $\E_w\overline X$ is the population mean $\mu$. The standard exponential bound applied to \eqref{mgf}, optimized over $t>0$, gives
\begin{equation}\label{tail}
 \Pp\{\sqrt n(\overline X-\mu)\ge u\}
 \le\exp\left(-\frac{2u^2}{(1-(n-1)/(N-1))(B-A)^2}\right),\qquad u>0.
\end{equation}
This is the correction in \cite{hyp}, replacing $1-(n-1)/N$ in Serfling's bound \cite{serf}. For related sampling bounds, see Bardenet and Maillard \cite[Corollary 2.5]{bm}. For general weights replace $\mu$ by $\E_w\overline X$. Reflecting the population gives the lower tail. Sharpness of the quadratic moment bound alone does not imply sharpness of \eqref{tail}.

\section{A tilted hypergeometric count}
\begin{lemma}\label{fisher}
Let $0\le D\le N$ be an integer and $\theta>0$. If
\[
 \Pp(K=j)=p_j\ \propto\ \binom nj\binom m{D-j}\theta^j,
\]
then $\Var K\le V_0=nm/[4(N-1)]$. For $n,m\ge2$ equality requires and is attained by $D=N/2$ and $\theta=1$.
\end{lemma}
\begin{proof}
Assume $0<D<N$, as the other cases are deterministic. Mark $D$ positions in two rows of lengths $n,m$ using \eqref{law} with weights $\theta,1$ on the respective rows. Then $K$ counts marks in the first row. Set
\[
 a=\E K,\quad b=n-a,\quad c=D-a,\quad d=m-c,\quad V=\Var K.
\]
All four expected cell counts are positive.

\paragraph{Two row bounds.}
Write $e_j$ for the elementary symmetric sum of degree $j$ in the weights of all positions except a specified pair with weights $u,v$. Use $e_0=1$ and zero outside the possible range. The four unnormalized probabilities of the two indicators are
$e_D,ue_{D-1},ve_{D-1},uve_{D-2}$.
Newton's inequality for $e_j/\binom{N-2}j$ and strict log concavity of the binomial coefficients give $e_{D-1}^2>e_De_{D-2}$. The same strict inequality is immediate when the right side vanishes. Hence the two indicators have strictly negative covariance. Within each row the indicators are exchangeable. Adding their variances and using $\Var(D-K)=V$ gives
\begin{equation}\label{rows}
 V\le ab/n,\qquad V\le cd/m ,
\end{equation}
with strict inequality for a row of length greater than one.

\paragraph{A stationary identity.}
Differentiate with respect to $\log\theta$. The derivative of $\E f(K)$ is $\Cov(f(K),K)$, so the derivative of $V$ is $\E(K-a)^3$. At either end of the parameter line the law converges to a point mass. Thus a global maximum occurs at a finite parameter, where the third central moment vanishes. Work at such a maximum.

The adjacent probabilities satisfy
\[
 (j+1)(m-D+j+1)p_{j+1}=\theta(n-j)(D-j)p_j .
\]
Sum this identity, first as written and then after multiplication by $j+1-a$. The zero third central moment yields
\[
 ad+V=\theta(bc+V),\qquad
 (a+d)V=\theta\{bc+V-(b+c)V\}.
\]
Eliminating $\theta$ gives the key identity
\begin{equation}\label{phi}
 \Phi(V)=1,\qquad
 \Phi(v)=\frac{(a+d)v}{ad+v}+\frac{(b+c)v}{bc+v}.
\end{equation}
For the fixed four cell means the function $\Phi$ is strictly increasing on $[0,\infty)$.

\paragraph{Both rows of length at least three.}
Suppose $V\ge V_0$. Write $a=n(1+x)/2$ and $c=m(1+y)/2$. By \eqref{rows},
\[
 x^2<\frac{n-1}{N-1},\qquad y^2<\frac{m-1}{N-1}.
\]
Clearing denominators in \eqref{phi} at $v=V_0$ gives
\begin{align*}
 &\frac{16(N-1)}{n^2m^2}\{\Phi(V_0)-1\}(ad+V_0)(bc+V_0)\\
 &\hspace{12mm}=(m-1)x^2+(n-1)y^2+2xy-(N-1)x^2y^2 .
\end{align*}
Use the bound on $x^2$ for half of the last term and that on $y^2$ for the other half. The right side is at least
\[
 \tfrac12\{(m-1)x^2+(n-1)y^2\}+2xy
 \ \ge\sqrt{(m-1)(n-1)}\,|xy|+2xy\ge0 .
\]
The first comparison is strict if $xy\ne0$. If exactly one variable is zero, the original expression is strictly positive. Consequently $\Phi(V_0)\ge1=\Phi(V)$, forcing $V=V_0$ and $x=y=0$. Thus $D=N/2$, and the first stationary identity gives $\theta=1$. Conversely, in this case the probability of two specified marks is $D(D-1)/(N(N-1))$, which gives $V=V_0$.

\paragraph{A short row.}
Exchange the two rows if needed. When $n=1$ the Bernoulli variance bound is enough. When $n=2\le m$ and $D=1$ or $N-1$, the variance is at most $1/4<V_0$. Otherwise the three masses are proportional to $L,M\theta,R\theta^2$ with $L,M,R>0$. Set
\[
 r=\frac{M}{\sqrt{LR}}=2\sqrt{\frac{D(N-D)}{(D-1)(N-D-1)}},
 \qquad z=\log(\theta\sqrt{R/L}).
\]
The masses are proportional to $\ee^{-z},r,\ee^z$. Thus
\[
 V=\frac{2r\cosh z+4}{(r+2\cosh z)^2},\qquad
 \frac{2N}{N-2}\le r\le4 .
\]
The lower bound on $r$ follows by maximizing $D(N-D)$, and the upper bound follows since each of $D$ and $N-D$ is at least two. The derivative with respect to $s=\cosh z$ has sign $r^2-2rs-8$, strictly negative for $s>1$. Therefore $V\le2/(r+2)\le (N-2)/(2(N-1))$. Equality requires $D=N/2$ and $z=0$, hence $\theta=1$.
\end{proof}

\section{Arbitrary weights and the exponential bound}
Scale the values to $[0,1]$. The variance as a function of each $x_i$ separately is a quadratic with strictly positive leading coefficient $\Var_w\ind_{\{i\in S\}}$. A maximum on the cube is therefore attained only at vertices. At a nonconstant vertex let $A_1$ be the set of $D$ ones. The law of $K=|S\cap A_1|$ is
\[
 p_j\propto e_j(w_{A_1})e_{n-j}(w_{A_1^c}).
\]
If the weights are constant within each class with ratio $\theta$, the corresponding law is
\[
 q_j(\theta)\propto\binom Dj\binom{N-D}{n-j}\theta^j
 \propto\binom nj\binom m{D-j}\theta^j .
\]
Both have the same finite interval of support. The mean of $q$ increases strictly from one endpoint to the other as $\log\theta$ varies, since its derivative is the positive variance. Choose the unique $\theta$ matching the mean of $p$.

By Newton's inequality the ratio
\[
 \frac{p_j}{q_j(\theta)}\propto
 \frac{e_j(w_{A_1})}{\binom Dj}
 \frac{e_{n-j}(w_{A_1^c})}{\binom{N-D}{n-j}}\theta^{-j}
\]
is log concave. If the laws differ, the positive values of $p_j-q_j$ form an integer interval $[u,v]$. The polynomial $h(j)=(j-u+1/2)(j-v-1/2)$ is negative on this interval and positive at all other integers. By equality of masses and means,
\[
 \sum_j j^2(p_j-q_j)=\sum_j h(j)(p_j-q_j)<0 .
\]
Thus the variance under $p$ is at most that under $q$, with equality only for identical laws. Lemma \ref{fisher} proves \eqref{var}.

If $n,m\ge2$, equality requires $D=N/2$ and $\theta=1$. The support then contains an interior integer. At this integer both normalized symmetric sums in the ratio must attain equality in Newton's inequality, since each is log concave and the ratio is constant. This forces equal weights within each class, and $\theta=1$ makes the two weights equal. For $n=1$ or $m=1$ apply the variance bound for one bounded observation to the selected or omitted value.

For completeness, differentiate $\prod_{i=1}^s(1+w_i z)$ exactly $j-1$ times, where $1\le j<s$. The derivative is real rooted with negative roots. Normalize its constant term to one and write it as $\prod_{i=1}^{s-j+1}(1+v_i z)$. Comparing the first two coefficients using $\sum v_i^2\ge(\sum v_i)^2/(s-j+1)$ gives log concavity at $j$. Equality makes all the derivative's roots coincide. Working back one derivative at a time gives the same property for the original polynomial, since a translated power of degree at least three plus a nonzero constant cannot have all its roots real.

Finally set $H(t)=\log\E_w\exp(t(Z-\E_w Z))$ on the original scale. Multiplying each weight by $\ee^{t x_i}$ gives another law of the form \eqref{law}, with $\Var_{w(t)}Z=H''(t)$. The uniform bound \eqref{var} and $H(0)=H'(0)=0$ give \eqref{mgf} by two integrations. For even $N$ the balanced population with equal weights attains \eqref{var}, so $H''(0)$ also proves optimality of the quadratic coefficient.\hfill$\square$

\section{The best constant for odd populations}\label{odd}
Return to $x_i\in[0,1]$, and write $M_{n,m}=\sup_{x,w}\Var_w Z$. By complementing $S$ and replacing the weights by their reciprocals we may assume $n\le m$. Theorem~\ref{main} settles the even case and the single-observation case. To treat the remaining sizes we optimize the actual variance in a Fisher noncentral hypergeometric family. This is distinct from approximating this variance at a specified parameter \cite{eisinga,bockholt}.

\begin{theorem}\label{oddmain}
Suppose $N=n+m$ is odd, $2\le n<m$. Let $D_+=(N+1)/2$ and put
\[
 P_D(\theta)=\sum_j\binom nj\binom m{D-j}\theta^j,\qquad
 \mathcal D=\theta\,\frac{d}{d\theta},\qquad v_D=\mathcal D^2\log P_D .
\]
There is a unique global maximizer $\theta_*$ of $v_{D_+}$ on $(0,\infty)$, and $0<\theta_*<1$. We have
\begin{equation}\label{best}
 M_{n,m}=v_{D_+}(\theta_*),\qquad V_0(1-N^{-2})<M_{n,m}<V_0,
 \qquad V_0=\frac{nm}{4(N-1)}.
\end{equation}
Up to replacing every value by its reflection $1-x_i$, equality requires exactly $D_+$ ones, the rest zeros, and weights constant on each class with ratio $\theta_*$ (ones to zeros). These conditions suffice. In particular
\[
 \theta_*=\sqrt{(m-1)/(m+3)},\quad M_{2,m}=(1+\sqrt{(N+1)/(N-3)})^{-1}\quad(n=2).
\]
\end{theorem}
The best uniform coefficient of $t^2$ in the centered log moment generating function in this class is $M_{n,m}/2$. This follows by repeating the two integrations in Section~3, and testing the second derivative at zero. The left endpoint in \eqref{best} is the optimum under equal weights, as follows by maximizing the ordinary hypergeometric variance over integer $D$.

\paragraph{Reduction.}
Section~3 reduces the maximum to the distributions of Lemma~\ref{fisher}. The support is finite, and the variance tends to zero at either end of the parameter line. Replacing $(D,\theta)$ by $(N-D,1/\theta)$ interchanges $K$ and $n-K$, so it suffices to take $D\ge D_+$. For $D=D_+$ the support is $0,\ldots,n$ and contains an interior integer. Thus the strict convexity and equality analysis in Section~3 apply. For $n=2$ the calculation in the lemma gives
\[
 \max_{\theta>0} v_D(\theta)=\left(1+\sqrt{\frac{D(N-D)}{(D-1)(N-D-1)}}\right)^{-1}
 \qquad (2\le D\le N-2).
\]
This increases strictly with $D(N-D)$. For $D=N-1$ the variance is at most $1/4$. At the optimum the endpoint masses coincide, yielding the stated radical. Henceforth assume $n\ge3$.

\subsection{Identities at a stationary point}
Keep the notation $a,b,c,d,V$ from Lemma~\ref{fisher} and set $\mu_j=\E(K-a)^j$. Let
\[
 x=2a/n-1,\quad y=2c/m-1,\quad r=2D-N=nx+my,\quad u=1-V/V_0.
\]
Define the following polynomials, with $y=(r-nx)/m$:
\begin{align*}
 S_0&=(m-1)x^2+(n-1)y^2,\quad H=N-nx^2-my^2+2xy,\\
 Q&=S_0+2xy-(N-1)x^2y^2,\qquad J(u,x)=Q-u(H-u).
\end{align*}
Summing the adjacent probability identity gives
$\E[K(m-D+K)f(K)]=\theta\E[(n-K)(D-K)f(K+1)]$.
Taking $f(K)=1$ and $K-a$ yields
\[
 ad+V=\theta(bc+V),\quad
 (a+d)V+\mu_3=\theta\{bc+V-(b+c)V+\mu_3\}.
\]
Elimination and expansion give
\begin{align}
 \frac{n^2m^2}{16(N-1)}J(u,x)
 &=(a+d)V(bc+V)+(b+c)V(ad+V)\notag\\
 &\quad -(ad+V)(bc+V)=-(bc-ad)\mu_3 .\label{eqJ}
\end{align}
At a stationary point of $v_D$ we have $\mu_3=0$, so $Q=u(H-u)$. Using $f(K)=(K-a)^2$ and subtracting $(ad+V)V=\theta(bc+V)V$ gives
\[
 (1-\theta)(\mu_4-V^2)=\theta\{bc+V-2(b+c)V\}.
\]
Multiply by $bc+V$ and use \eqref{eqJ} with zero right hand side. Then
\[
 (bc-ad)(\mu_4-V^2)=V\{(a+d)(bc+V)-(b+c)(ad+V)\}.
\]
Writing $L=(\mu_4-V^2)/V^2\ge0$ and substituting the cell means gives
\begin{equation}\label{fourth}
 xA=yB,\quad A=m(1-y^2)-2LV-4V/m,\quad B=n(1-x^2)-2LV-4V/n .
\end{equation}

\subsection{A trial point in the middle class}
At $r=1$ and $\theta=1$ we have $x=y=1/N$,
\[
 V=V_0(1-N^{-2}),\qquad
 \mu_3=V\frac{(N-2D)(N-2n)}{N(N-2)}<0.
\]
These identities follow from the first three falling factorial moments
$\E(K)_{\underline j}=(n)_{\underline j}(D)_{\underline j}/(N)_{\underline j}$.
The mean is strictly increasing from zero to $n$, so there is a unique $\theta_0<1$ for which $a=n/2$. At that parameter, for positive distances $h$ in the support and $C=(m+1)/2$,
\[
 \frac{\Pp(K=n/2+h)}{\Pp(K=n/2-h)}=\theta_0^{2h}\frac{C+h}{C-h}.
\]
Its logarithm divided by $2h$ is strictly increasing, since $\atanh(z)/z$ increases on $(0,1)$. The differences of the two masses therefore change sign from negative to positive. Their $h$-weighted sum is zero and they cannot all vanish, since $n\ge3$ allows at least two distances. Weighting further by $h^2$ gives $\mu_3>0$. Thus the variance has an interior maximum on $[\theta_0,1]$ strictly above the equal-weight value.

At this maximum $0<x<1/N<y<1/m$. In \eqref{fourth},
\[
 A-B=m-n+nx^2-my^2+4V(1/n-1/m)>0,
\]
so $A>0$ since $x<y$. Also
\begin{align*}
 mB-nA&=mn(y^2-x^2)-2LV(m-n)-4V(m/n-n/m)\\
 &\le n/m-(m-n)(N+1)/N<0
\end{align*}
by the equal-weight lower bound. Hence $0<x/y<n/m$. On the segment $nx+my=1$, $0\le x/y\le n/m$, the convex quadratic $S_0+2xy$ has endpoint values
\[
 (n-1)/m^2,\qquad \{nmN-(m-n)^2\}/(m^2+n^2)^2 .
\]
The second divided by the first is at most $\frac{n}{n-1}\frac{1+n/m}{(1+n^2/m^2)^2}\le27/16$, using $1+t\le(9/8)(1+t^2)^2$ for $t\ge0$ (already $1-8t+18t^2>0$). Also $nx^2+my^2\le1/m$ and $H-u\ge N-1/m-1/N^2>9N/10$. Thus $u=Q/(H-u)$ at the trial point satisfies
\begin{equation}\label{trial}
 u<\min\{N^{-2},\,2(n-1)/(m^2N)\}.
\end{equation}

\subsection{Excluding all other classes}
Any global maximum is stationary and satisfies \eqref{trial}. Suppose first that $N\ge9$, so $P=(m-1)(n-1)\ge10$. The two row bounds imply
\[
 (N-1)x^2\le n-1+mu,\qquad (N-1)y^2\le m-1+nu .
\]
Apply these to equal halves of the negative quartic term. Since $2|xy|\le S_0/\sqrt P$,
\[
 Q\ge\left(\tfrac12-\frac1{2N(n-1)}-\frac1{\sqrt P}\right)S_0>\frac{5}{36}S_0 .
\]
Now $Q=u(H-u)\le1/N$ since $H\le N$. Insert $S_0<36/(5N)$ back into the bound, using $x^2y^2\le S_0^2/(4P)$:
\begin{equation}\label{localize}
 Q\ge\left(1-\frac1{\sqrt P}-\frac{(N-1)S_0}{4P}\right)S_0>\frac49 S_0,\qquad S_0<\frac9{4N}.
\end{equation}
If $r\ge3$, Cauchy's inequality gives
$S_0\ge r^2/(n^2/(m-1)+m^2/(n-1))\ge9(n-1)/(2m^2)$.
Hence $Nu\ge Q>2(n-1)/m^2$, contradicting \eqref{trial}. The positive odd integer $r$ is one.

\subsection{Uniqueness}
Fix the optimal deficit $u_*$ and $r=1$. All candidate points, and $x_0=1/N$, are in the interval $S_0\le9/(4N)$. Put $\rho=n/m$. On this interval
\begin{align*}
 \tfrac12 J_{xx}
 &=m-1+(n-1)\rho^2-2\rho+u_*(n+m\rho^2+2\rho)
 -(N-1)(y^2+\rho^2x^2-4\rho xy)\\
 &\ge m-1-\frac1{n-1}-3(N-1)\frac{S_0}{n-1}>0
\end{align*}
since $m\ge5,n\ge3$. Moreover,
\[
 J_x(u_*,x_0)=\frac{2(m-n)}m\left(1-\frac{u_*}N-\frac{N-1}{N^3}\right)>0 .
\]
We have $J(N^{-2},x_0)=0$ by \eqref{eqJ}, and $J$ is strictly decreasing in $u$ there for $0\le u\le N^{-2}$. It follows that $J(u_*,x_0)>0$ and by strict convexity no candidate root lies at or above $x_0$.

For $x<x_0$ we have $bc-ad=nm(y-x)/2>0$. Along the actual law parametrized by $\log\theta$, $x'=2V/n>0$. At a maximum, $u'=0$ and $\mu_3'=V''\le0$. Differentiating \eqref{eqJ} thus forces $J_x(u_*,x)\ge0$. A strictly convex function has at most one zero of this kind. This proves uniqueness and $\theta_*<1$.

In fact $x_*>0$. Otherwise $x_*<0$ because $\mu_3>0$ at $x=0$. Between $x_*$ and zero there is an interior minimum of $V$ with deficit $u_2>u_*$, say at $x_2$. The entire interval satisfies the bound on $S_0$. Since $H(x_*)>2$,
$J(u_2,x_*)=-(u_2-u_*)(H(x_*)-u_*-u_2)<0$.
The same strict convexity holds with $u_2$ fixed, forcing $J_x(u_2,x_2)>0$, contrary to \eqref{eqJ} differentiated at a minimum.

For $n\ge3$ and $N<9$ only $(n,m)=(3,4)$ remains. For $D\ge5$ apply Lemma~\ref{fisher} with row sizes $D,N-D$ and $n$ marks. Its bound is at most $10/24<24/49$, the central equal-weight variance. For $D=4$ we have $P_D=1+12\theta+18\theta^2+4\theta^3$. The derivative of the variance with respect to $\theta$, multiplied by $P_D^3/12$, is
\[
 1+9\theta^2+80\theta^3-60\theta^4-36\theta^5-20\theta^6-24\theta^7.
\]
There is one sign change and opposite signs at zero and one. This proves the remaining case of Theorem~\ref{oddmain}.\hfill$\square$

\section{Size of the parity correction}
\begin{theorem}
As $N$ tends to infinity through odd integers the following estimates hold uniformly for $2\le n<m$, with $T=m^2-mn+n^2$:
\begin{align}
 1-M_{n,m}/V_0&=\frac{(n-1)(m-1)}
 {N\{n^2(n-1)+m^2(m-1)\}}\{1+O(N^{-1})\},\label{asym}\\
 \log\theta_*&=-2(m-n)T^{-1}\{1+O(N^{-1})\},\label{theta}\\
 M_{n,m}/V_0-(1-N^{-2})&=\frac{(m-n)^2}{N^2T}\{1+O(N^{-1})\}.\label{gain}
\end{align}
\end{theorem}
\begin{proof}
The polynomial $P_D(z)$ is the coefficient of $w^{N-D}$ in $(w+z)^n(w+1)^m$. For $\operatorname{Im}z>0$ all roots in $w$ lie in the open lower half-plane or at $-1$. Differentiation in $w$ preserves this property. Indeed, in the upper half-plane the imaginary part of the logarithmic derivative is negative, and it is still negative on the real line away from $-1$ if there is at least one nonreal root. If all roots are $-1$ the claim is immediate. Evaluation at $w=0$ after $N-D$ differentiations shows $P_D(z)\ne0$. By conjugation and positivity its roots are real and nonpositive. Thus $P_D(\theta z)/P_D(\theta)$ factors into Bernoulli generating functions. If $s_i$ are the variances of the corresponding independent summands, then
$\mu_4-3V^2=\sum_i s_i(1-6s_i)$ by expansion, so $LV=2V+O(1)$, since $\sum_i s_i=V$ and $s_i\le1/4$.

At the maximum $4V=nm/N+O(1)$, $0\le x\le1/N$, $1/N\le y\le1/m$ (for $n=2$ use $x=0$). Hence \eqref{fourth} gives
\[
 A=m^2/N+O(1),\quad B=n^2/N+O(1),\quad x/y=n^2/m^2+O(1/N).
\]
The last division is uniform since $m>N/2$. Subject to $nx+my=1$, the minimum of $S_0$ and its minimizing ratio are
\[
 S_*=\frac{(n-1)(m-1)}{n^2(n-1)+m^2(m-1)},\qquad
 (x/y)_{\min}=\frac{n(n-1)}{m(m-1)}.
\]
The ratios differ by $O(1/N)$, hence each coordinate differs by $O(N^{-2})$ using $y=1/(m+n(x/y))$. The linear variation on the constraint vanishes, so $S_0=S_*+O(N^{-3})$. Also $S_*\ge(n-1)/(2m^2)$, $|xy|=O(n^2/N^4+N^{-3})=O(S_*/N)$ and $(N-1)x^2y^2=O(N^{-3})$. Thus $Q=S_*(1+O(1/N))$ and $H-u=N+O(1/N)$, proving \eqref{asym}.

For a relative estimate even when $R=m-n$ is small, put $h=y-x$. Then
\[
 h=\frac{A-B}{nB+mA},\quad
 A-B=R(1+4V/(nm))+nx^2-my^2=R\{1+O(1/N)\},\quad
 nB+mA=T+O(N).
\]
Here $R\ge1$, $T\ge N^2/4$. Thus $h=(R/T)(1+O(1/N))$ and
$1-\theta_*=(bc-ad)/(bc+V)=2h/\{(1-x)(1+y)+4V/(nm)\}$, which proves \eqref{theta}. Substitute $x=(1-mh)/N$, $y=(1+nh)/N$ into $Q,H$ and use subscript zero for $h=0$, $u_0=N^{-2}$. Expansion gives
\begin{align*}
 Q_0-Q&=2Rh/N-Th^2/N+O(h^2+Rh/N^3),\\
 H_0-H&=O(Nh^2+Rh/N^2).
\end{align*}
For the quartic term use $xy=(1-Rh-mnh^2)/N^2$. Equation \eqref{eqJ} has zero right hand side both at the equal-weight point ($bc=ad$) and at the optimum ($\mu_3=0$). Subtraction gives
\[
 (u_0-u)(H-u_0-u)=Q_0-Q-u_0(H_0-H)
 =\frac{R^2}{NT}\{1+O(1/N)\}.
\]
The factor $H-u_0-u=N+O(1/N)$ gives \eqref{gain}.
\end{proof}
For fixed $n$, the relative deficit is asymptotic to $(n-1)/N^3$. If the sizes differ by one, the relative gain over equal weights is asymptotic to $4/N^4$.

\section{A consequence for exchangeable variables}
For exchangeable $X_1,\ldots,X_N\in[-1,1]$, write $\bar X=N^{-1}\sum X_i$ and let $C_N$ be the smallest constant such that for every $a\in\mathbb R^N$ and $\lambda\in\mathbb R$,
\[
 \log\E\exp\{\lambda\textstyle\sum_i a_i(X_i-\bar X)\}
 \le \frac{\lambda^2 C_N}{2}\sum_i(a_i-\bar a)^2 .
\]
Here $a_i$ are linear coefficients, distinct from the sampling weights of \eqref{law}. See Barber \cite{barber} and Lee and Kim \cite{lk}. By the two-level reduction of Lee and Kim \cite[Remark 1 and its verification]{lk},
\[
 C_N=\max_{1\le k,s<N}\frac{8N}{s(N-s)}
 \sup_{t\ne0}\frac{\log\E\exp\{t(H_{N,k,s}-ks/N)\}}{t^2},
\]
where $H_{N,k,s}$ counts marked elements in a uniform $s$-subset with $k$ marks in the population. Apply \eqref{mgf} to the binary population. Taking $t\to0$ and $k=\lfloor N/2\rfloor$ for the converse bound gives
\[
 \frac{4\lfloor N^2/4\rfloor}{N(N-1)}\le C_N\le\frac{N}{N-1}.
\]
Thus $C_N=N/(N-1)$ for even $N$, and $C_N=1+1/N+O(N^{-2})$ for both parities. This application uses the cited variational reduction. The preceding sampling theorems do not rely on it.

\paragraph{Reproducibility.}
The proofs above are analytical. Optional small-case checks are included in the source archive. From \texttt{anc/}, run \texttt{python -B mean\_checks.py} and \texttt{python -B odd\_mean.py} with Python 3.10 or later. Compare the outputs with the corresponding JSON files. The first checks exact examples of two-class and general product weights. The second uses integer polynomials to compare central and noncentral populations for odd $5\le N\le49$.

\begingroup\small\raggedright

\endgroup
\end{document}